\documentclass[11pt]{amsart}
\usepackage{amssymb,booktabs}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Cs}{\C^{*}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\mldeg}{\operatorname{mldeg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Conf}{\operatorname{Conf}}
\newcommand{\type}{\operatorname{type}}
\newcommand{\stirling}[2]{\genfrac\{\}{0pt}{}{#1}{#2}}
\newcommand{\tg}{\mathrm{gen}}
\newcommand{\tone}{\mathrm{one}}
\newcommand{\tsingle}{\mathrm{single}}
\newcommand{\tzrow}{\mathrm{zrow}}
\newcommand{\tzcol}{\mathrm{zcol}}
\newcommand{\tdiag}{\mathrm{diag}}
\newcommand{\ttriple}{\mathrm{triple}}
\newcommand{\tzero}{\mathrm{zero}}

\title[ML degrees of cycle and series-parallel graphical models]{Maximum likelihood degrees of discrete graphical models on cycles and series-parallel graphs}
\author{Shankar Sivarajan}
\makeatletter
\g@addto@macro\@setauthors{%
  \begin{center}\footnotesize
  Department of Computational Medicine and Bioinformatics\\
  University of Michigan, Ann Arbor, MI, USA\\
  \href{mailto:sivarajn@umich.edu}{\texttt{sivarajn@umich.edu}}
  \end{center}}
\makeatother

\begin{document}

\begin{abstract}
Let $G$ be a graph with a vertex $v$ of degree two, and consider the discrete graphical model on $G$. We prove that its maximum likelihood degree is a signed integral, with respect to the Euler characteristic, of $\beta^{X}$ over the parameters of the model on $G-v$, where $X$ is the number of states of $v$ and $\beta$ is the beta invariant of the matroid of the columns of $[\Id\mid A]$, where $A$ is the marginal on the two neighbors of $v$. This extends a formula for no-three-way interaction models. As a function of $X$, the maximum likelihood degree is therefore an exponential polynomial; its bases are bounded by a beta invariant determined by the ranks of the possible marginals, and the coefficient of the largest base on a cycle with a binary vertex is the maximum likelihood degree of a very affine variety. For the cycle with vertex sizes $2,J,K,L$, we give a closed formula as a sum over two set partitions, and for every cycle with a binary vertex, we give a transfer-matrix formula. For series-parallel graphs whose vertices are binary, apart from vertices of degree two with binary neighbors, the Euler-characteristic law of the marginal is governed by three numbers that compose under series and parallel connection by two explicit bilinear rules, each isomorphic to multiplication in $\C\times\C[\epsilon]/(\epsilon^2)$. This gives closed formulas for every such graph, among them $(2n-5)2^{n-3}(2^K-2)+1$ for the cycle of length $n$ with one vertex of size $K$ and all others binary, and $3(N-1)\prod_iQ_i-3e_{N-1}(Q)+4$, with $Q_i=2^{X_i}-1$, for the complete bipartite graph $K_{2,N}$ with binary hubs and other vertices of sizes $X_1,\dots,X_N$.
\end{abstract}

\maketitle

\section{Introduction}

A discrete graphical model on a graph $G$ consists of the joint distributions of random variables indexed by the vertices of $G$ that factor as a product of functions of the pairs of variables joined by edges~\cite{Lauritzen}. (By contrast, for graphical models with clique potentials, the maximum likelihood estimate has a rational closed form exactly when $G$ is decomposable, that is, chordal~\cite[Prop.~4.18]{Lauritzen}, \cite[Thm.~4.4]{GMS}; the smallest nondecomposable graph is the four-cycle.) For four binary variables, the pairwise and clique models coincide, and Geiger, Meek, and Sturmfels found that the maximum likelihood degree is $13$~\cite[p.~1484]{GMS}; Am\'endola et al.\ revisited this value from the point of view of toric geometry~\cite{AmendolaEtAl}. For the pairwise model, the maximum likelihood degree measures the algebraic complexity of the estimate---the number of complex critical points of the likelihood function on the model for generic data~\cite{CHKS,Huh}---and can exceed $1$ even for chordal graphs: the triangle with vertex sizes $I,J,K$ is the no-three-way interaction model (with maximum likelihood degree $3$ when $I=J=K=2$). For this model, Brysiewicz and Maraj gave a closed formula when one variable is binary~\cite{BM}, and the maximum likelihood degree is $(-1)^{(I-1)(J-1)}\int\beta(M_A)^K\,d\chi(A)$ in general~\cite{SivarajanMLD}, where $A$ runs over the $I\times J$ matrices with nonzero entries modulo row and column scaling, $M_A$ is the matroid of the columns of $[\Id_I\mid A]$, $\beta$ is Crapo's beta invariant~\cite{Crapo}, and the integral is with respect to the Euler characteristic~\cite{Viro}.

We extend this formula from the triangle to any graph with a vertex $v$ of degree two (Theorem~\ref{thm:slice}):
\[
\mldeg(G)=(-1)^{\dim\Phi'}\int_{\Phi'}\beta\bigl(M_{A(\varphi)}\bigr)^{X}\,d\chi(\varphi).
\]
Here $X$ is the number of states of $v$, the integral is over a torus $\Phi'$ that parametrizes the model on $G-v$ up to scaling at the two neighbors $u$ and $w$ of $v$, and $A(\varphi)$ is the marginal on $u$ and $w$. Its entries may vanish. By the theorem of Clarke, Ho\c{s}ten, Kushnerchuk, and Oldekop~\cite{CHKO}, $\beta(M_A)$ is the maximum likelihood degree of the independence model scaled by $A$ when $A$ has no zero entries. The integrand depends only on the matroid of $[\Id\mid A]$, so $\mldeg(G)$ is an exponential polynomial in $X$ whose bases are the beta invariants of the marginals that occur. If every marginal has rank at most $r$, the bases are at most $\sum_{i<r}\binom{d_1-1}{i}\binom{d_2-1}{i}$, where $d_1$ and $d_2$ are the sizes of $u$ and $w$ (Proposition~\ref{prop:upper} and Corollary~\ref{cor:bases}); this is the value of the beta invariant for generic marginals of rank $r$ (Proposition~\ref{prop:rankr}). On a cycle with a binary vertex, the coefficient of the largest base is the maximum likelihood degree of a very affine variety, the set of parameters whose marginal has no vanishing entry or $2\times2$ minor, so it is nonnegative (Proposition~\ref{prop:top}).

To evaluate the integral, we push the Euler characteristic forward to the marginal. Two lemmas do most of the work. The first describes the pushforward of the uniform measure on the torus of $\PP^{J-1}$ through a $2\times J$ matrix (Lemma~\ref{lem:P}): it vanishes if any column is zero, and otherwise depends on the set of distinct columns as points of $\PP^1$ (up to automorphism of $\PP^1$, only on its cardinality). The second (Lemma~\ref{lem:glue}) is that the parameter tori of graphs glued at one or two vertices are products, with the marginal given by a matrix product or a Hadamard product. With these we obtain the following.
\begin{itemize}
\item For the four-cycle with vertex sizes $2,J,K,L$, a closed formula as a sum over pairs of set partitions of $[J]$ and $[L]$ (Theorem~\ref{thm:c4}). For $J=L=2$ it gives $6\cdot2^K-11$, which is $13$ at $K=2$.
\item For every cycle with a binary vertex, a formula in terms of a transfer matrix indexed by the number of distinct points of a configuration and its incidence with $0$ and $\infty$ (Theorem~\ref{thm:onebinary}). For one intermediate vertex it is the formula of Brysiewicz and Maraj for $2\times J\times K$ tables.
\item For a class of series-parallel graphs, those in which every vertex is binary except vertices of degree two whose neighbors are binary, a calculus of three numbers $(x,g,y)$ attached to a two-terminal network (Theorem~\ref{thm:sp}). Under parallel connection, $x$ and $y$ multiply and $g$ is a derivation over $x$; under series connection, the same holds for the linear combinations $s=3x+g-4y$, $t=4x+2g-4y$, and $u=x+g-y$, with $u$ a derivation over $t$. Closing a network $N$ with a vertex of size $K$ joined to both terminals gives the maximum likelihood degree $|4y-3x-(2^K-1)g|$.
\end{itemize}
The calculus gives closed formulas for binary cycles, theta graphs, and complete bipartite graphs $K_{2,N}$ (Corollary~\ref{cor:sp}). For instance, the cycle of length $n$ with one vertex of size $K$ and all other vertices binary has maximum likelihood degree $(2n-5)2^{n-3}(2^K-2)+1$, so the binary cycles of lengths $4,\dots,8$ have maximum likelihood degrees $13$, $41$, $113$, $289$, and $705$. The graph $K_{2,N}$ with binary hubs and other vertices of sizes $X_1,\dots,X_N$ has maximum likelihood degree $3(N-1)\prod_iQ_i-3e_{N-1}(Q)+4$, where $Q_i=2^{X_i}-1$ and $e_{N-1}$ is the elementary symmetric polynomial.

All results in this paper are proved. The proofs of Theorem~\ref{thm:sp} and Proposition~\ref{prop:paths} include finite computations with explicit tables (Tables~\ref{tab:Te} and~\ref{tab:par}), which can be checked by hand. Code that reproduces the computations in this paper is available at \url{https://github.com/shankarsivarajan/series-parallel-ml-degree}.
Graphs with separators of size three (such as $K_4$) and cycles with no binary vertex require vertices of higher degree or marginals of higher rank, and are not treated here (Section~\ref{sec:open}).

\section{Preliminaries}\label{sec:prelim}

\subsection{Graphical models}
Let $G$ be a finite simple graph without isolated vertices, and let each vertex $z$ have $X_z\ge1$ states, labeled $0,\dots,X_z-1$. A cell is a tuple $x=(x_z)_z$ of states, and for $F\subseteq V(G)$ we write $x_F$ for its restriction. The graphical model $\mathcal M_G\subseteq\PP^{\prod_zX_z-1}$ is the closure of the image of
\[
(\theta_e)_{e\in E(G)}\longmapsto\Bigl(\prod_{e\in E(G)}\theta_e(x_e)\Bigr)_x,\qquad\theta_e\in(\Cs)^{X_{e_1}\times X_{e_2}},
\]
a projective toric variety. Let $\mathcal H$ be the union of the coordinate hyperplanes and the hyperplane $\sum_xp_x=0$. The maximum likelihood degree $\mldeg(G)$ is the number of complex critical points of $\sum_xu_x\log p_x-u_+\log\sum_xp_x$ (with $u_+=\sum_xu_x$) on the smooth locus of $\mathcal M_G\setminus\mathcal H$ for generic data $u$. If $G$ is a tree, then $\mldeg(G)=1$ (Lemma~\ref{lem:tree}). We call a vertex with two states binary.

\subsection{Euler characteristics}
We use the Euler characteristic $\chi$ of complex algebraic varieties, which is additive over finite partitions into locally closed subvarieties and multiplicative on products, with $\chi(\Cs)=0$; integration of constructible functions and pushforward of constructible functions along morphisms are defined with respect to it, and Fubini's theorem holds~\cite[\S\S1--3, Thm.~3.A]{Viro} (see~\cite{CMS} for the comparison with compact supports). For a constructible function $f$ on $Y$ and a morphism $\pi\colon Y\to B$, the pushforward is $\pi_*f(b)=\int_{\pi^{-1}(b)}f\,d\chi$. We write $\one_S$ for the indicator function of $S$, $\delta_b=\one_{\{b\}}$, and call $\pi_*\one_Y$ the law of $\pi$. If a torus $\Cs$ acts freely on $Y$ preserving the fibers of $\pi$, then $\pi_*\one_Y=0$.

For $t\ge1$, let $\Conf_t(\Cs)$ be the space of ordered $t$-tuples of distinct points of $\Cs$. Fixing the first point at $1$ shows that $\Conf_t(\Cs)/\Cs\cong\Conf_{t-1}(\Cs\setminus\{1\})$, and projecting successively shows
\begin{equation}\label{eq:conf}
\chi\bigl(\Conf_t(\Cs)/\Cs\bigr)=(-1)^{t-1}(t-1)!,\qquad\chi\bigl(\Conf_t(\Cs\setminus S)\bigr)=\prod_{i=0}^{t-1}\bigl(-(|S|+i)\bigr)
\end{equation}
for a finite set $S\subset\Cs$.

\subsection{Beta invariants}
For a matroid $M$ on $E$, the beta invariant is~\cite[eq.~(1)]{Crapo}
\[
\beta(M)=(-1)^{\rk M}\sum_{S\subseteq E}(-1)^{|S|}\rk S.
\]
For a $d_1\times d_2$ matrix $A$ we write $M_A$ for the matroid of the columns of $[\Id_{d_1}\mid A]$. A zero column of $A$ is a loop, in which case $\beta(M_A)=0$. We use two lemmas from~\cite{SivarajanMLD}. If $v_1,\dots,v_n$ span $\C^r$ and $U\subseteq\PP^{r-1}$ is the complement of the hyperplanes $v_e\cdot x=0$, then $\chi(U)=(-1)^{r-1}\beta(M)$, where $M$ is the matroid of the $v_e$~\cite[Lemma~3.4]{SivarajanMLD}. In particular, the complement $U_A=\{y\in\PP^{d_1-1}:y_i\ne0,\ (A^{\top}y)_j\ne0\text{ for all }i,j\}$ satisfies
\begin{equation}\label{eq:UA}
\chi(U_A)=(-1)^{d_1-1}\beta(M_A).
\end{equation}
Second, for $Y=\{y\in(\Cs)^{d_1}:y_1=1\}\times(\Cs)^{d_2}$ and $g(y,\gamma)=y^{\top}A\gamma$,
\begin{equation}\label{eq:slicefiber}
\chi\bigl(g^{-1}(1)\bigr)=(-1)^{d_1+d_2}\beta(M_A).
\end{equation}
This is~\cite[Lemma~3.5]{SivarajanMLD}, which is stated for matrices with nonzero entries; its proof uses only that the columns of $[\Id\mid A]$ span $\C^{d_1}$, so~\eqref{eq:slicefiber} holds for every $A$.

\subsection{Corner coordinates}
The faces of $G$ are $\emptyset$, the vertices, and the edges. For a face $F$, let $\theta_F\colon\prod_{z\in F}\{0,\dots,X_z-1\}\to\Cs$ be a function with $\theta_F(x_F)=1$ whenever some coordinate of $x_F$ is $0$; such functions form a torus of dimension $\prod_{z\in F}(X_z-1)$.

\begin{lemma}[corner coordinates]\label{lem:corner}
The map $(\theta_F)_F\mapsto p$, $p(x)=\prod_F\theta_F(x_F)$, is an isomorphism from the product of these tori onto the dense torus $\Phi_G=\widehat{\mathcal M}_G\cap(\Cs)^{\prod X_z}$ of the affine cone over $\mathcal M_G$.
\end{lemma}

\begin{proof}
Every point of $\Phi_G$ is of the form $\prod_e\theta_e(x_e)$ times a constant, and multiplying each edge factor by suitable vertex factors and constants puts it in corner form, so the map is surjective. Put $g_S(x_S)=p(x_S,0)$ for $S\subseteq V(G)$, the value at the cell that agrees with $x_S$ on $S$ and is $0$ elsewhere. Then $g_S=\prod_{F\subseteq S}\theta_F$, where the product runs over faces, and since every subset of a face is a face, M\"obius inversion over the subsets of $F$ gives $\theta_F=\prod_{T\subseteq F}g_T^{(-1)^{|F\setminus T|}}$. So the inverse is a monomial map and the map is an isomorphism of tori.
\end{proof}

\section{Slicing at a vertex of degree two}\label{sec:slice}

Let $v$ be a vertex of $G$ with exactly two neighbors $u$ and $w$, and let $N=G-v$. We call $u$ and $w$ the terminals of $N$, and write $d_1=X_u$, $d_2=X_w$, and $X=X_v$.

\begin{definition}\label{def:law}
Let $\Phi'_N$ be the subtorus of $\Phi_N$ where $\theta_\emptyset=\theta_u=\theta_w=1$ in corner coordinates; it maps isomorphically onto the quotient of $\Phi_N$ by the scalings $p(x)\mapsto\lambda(x_u)\mu(x_w)p(x)$. (Note that $N$ may have isolated vertices or be disconnected; Lemma~\ref{lem:corner} still applies.) For $\varphi\in\Phi'_N$, the marginal is the $d_1\times d_2$ matrix
\[
A(\varphi)_{ij}=\sum_{x:\,x_u=i,\,x_w=j}\varphi(x).
\]
Its entries may vanish. The type of a matrix is its orbit under row and column scaling, and the law of $N$ is the pushforward $\mu_N$ of $\one_{\Phi'_N}$ to types.
\end{definition}

Since $\beta(M_A)$ depends only on the type of $A$, the function $\varphi\mapsto\beta(M_{A(\varphi)})$ is constructible on $\Phi'_N$.

\begin{theorem}\label{thm:slice}
For every $X\ge1$,
\[
\mldeg(G)=(-1)^{\dim\Phi'_N}\int_{\Phi'_N}\beta\bigl(M_{A(\varphi)}\bigr)^{X}\,d\chi(\varphi)=(-1)^{\dim\Phi'_N}\int\beta(M_A)^X\,d\mu_N(A).
\]
\end{theorem}

For $G$ a triangle, $\Phi'_N$ is the torus of $d_1\times d_2$ matrices with $a_{1j}=a_{i1}=1$, and Theorem~\ref{thm:slice} is~\cite[Thm.~2.1]{SivarajanMLD}.

\begin{proof}
\emph{Chart.} The faces of $G$ are those of $N$ together with $\{v\}$, $\{u,v\}$, and $\{v,w\}$. In corner coordinates for $G$ (Lemma~\ref{lem:corner}), write
\[
p(x,k)=\varphi(x)\,b_{x_u,k}\,c_{x_w,k},\qquad b_{ik}=\theta_u(i)\theta_{uv}(i,k),\quad c_{jk}=\theta_\emptyset\,\theta_w(j)\,\theta_v(k)\,\theta_{vw}(k,j),
\]
with $\varphi\in\Phi'_N$ and $k$ the state of $v$. Then $b_{0k}=1$, the map $(\theta_u,\theta_{uv})\mapsto b$ is an isomorphism onto $(\Cs)^{(d_1-1)X}$, and $(\theta_\emptyset,\theta_w,\theta_v,\theta_{vw})\mapsto c$ is an isomorphism onto $(\Cs)^{d_2X}$, by Lemma~\ref{lem:corner} for a single edge. So $\Phi_G\cong T':=\Phi'_N\times(\Cs)^{(d_1-1)X}\times(\Cs)^{d_2X}$. As in~\cite[Lemma~3.1]{SivarajanMLD}, a point of $\mathcal M_G\setminus\mathcal H$ has a unique representative in $\Phi_G$ with $\sum p=1$, so
\[
\mathcal M_G\setminus\mathcal H\cong V=\{f=1\}\subseteq T',\qquad f=\sum_{k=0}^{X-1}b_{\cdot k}^{\top}A(\varphi)\,c_{\cdot k},
\]
and $V$ is smooth because $f$ is homogeneous of degree one in $c$. By Huh's theorem~\cite[Thm.~1]{Huh}, $\mldeg(G)=(-1)^{D-1}\chi(V)$ with $D=\dim T'$.

\emph{Fibers.} The fiber of $V\to\Phi'_N$ over $\varphi$ is $\{\sum_kg_k(b_{\cdot k},c_{\cdot k})=1\}$, where each $g_k$ is the function $g$ of~\eqref{eq:slicefiber} for the matrix $A(\varphi)$, homogeneous of degree one under the scaling action of $\Cs$ on $c_{\cdot k}$. By~\cite[Lemma~3.3]{SivarajanMLD}, with $\chi(Y)=0$, and~\eqref{eq:slicefiber}, the fiber has Euler characteristic $-(-1)^{(d_1+d_2-1)X}\beta(M_{A(\varphi)})^X$. Integrating over $\Phi'_N$, the sign is $(-1)^{D-1}\cdot(-1)\cdot(-1)^{(d_1+d_2-1)X}=(-1)^{\dim\Phi'_N}$.
\end{proof}

Grouping by the value of $\beta$,
\begin{equation}\label{eq:weights}
\mldeg(G)=(-1)^{\dim\Phi'_N}\sum_{s\ge1}W(s)\,s^{X},\qquad W(s)=\chi\bigl(\{\varphi\in\Phi'_N:\beta(M_{A(\varphi)})=s\}\bigr),
\end{equation}
so for fixed sizes of the other vertices, $\mldeg(G)$ is an exponential polynomial in $X$.

\begin{lemma}[gluing]\label{lem:glue}
\begin{enumerate}
\item \emph{Parallel connection.} Let $N_1$ and $N_2$ have terminals $u,w$ and no other common vertex, and suppose at most one of them contains the edge $uw$. Then $\Phi'_{N_1\parallel N_2}=\Phi'_{N_1}\times\Phi'_{N_2}$, and $A(\varphi_1\varphi_2)=A(\varphi_1)\odot A(\varphi_2)$, the entrywise product.
\item \emph{Series connection.} Let $N_1$ have terminals $u,m$ and $N_2$ terminals $m,w$, with only $m$ in common, and let $N_1\cdot N_2$ be their union with terminals $u,w$. Then
\[
\Phi'_{N_1\cdot N_2}=\Phi'_{N_1}\times(\Cs)^{X_m-1}\times\Phi'_{N_2},\qquad A(\varphi)=A(\varphi_1)\operatorname{diag}(1,\theta_m)A(\varphi_2),
\]
where $\theta_m=(\theta_m(1),\dots,\theta_m(X_m-1))$.
\end{enumerate}
In both cases the law of the composite depends only on the laws of $N_1$ and $N_2$, and bilinearly.
\end{lemma}

\begin{proof}
The faces of the composite are the union of the faces of $N_1$ and $N_2$. In the parallel case, the common faces are $\emptyset$, $\{u\}$, and $\{w\}$ by the hypothesis on $uw$; in the series case, they are $\emptyset$ and $\{m\}$. Removing $\theta_\emptyset,\theta_u,\theta_w$, the corner coordinates of the composite are those of $N_1$ and $N_2$, together with $\theta_m$ in the series case. The marginals follow by summing $p=\varphi_1\varphi_2$, or $p=\varphi_1\theta_m\varphi_2$, over the internal states, which separate. The type of $A_1\odot A_2$ depends only on the types of $A_1$ and $A_2$. In the series case, replacing $A_1$ by $R_1A_1C_1$ and $A_2$ by $R_2A_2C_2$ with diagonal $R_i,C_i$ changes $A_1\operatorname{diag}(1,\theta_m)A_2$ by row and column scaling and by a translation of the torus of $\theta_m$, which preserves $\chi$. Bilinearity follows from Fubini's theorem.
\end{proof}

The hypothesis on $uw$ in~(1) is necessary: two parallel edges define the same model as one edge, but when $d_1,d_2\ge2$, the product formula would give the law $\chi\bigl((\Cs)^{(d_1-1)(d_2-1)}\bigr)\mu_{uw}=0$.

\begin{lemma}[trees]\label{lem:tree}
If $G$ is a tree, then $\mldeg(G)=1$.
\end{lemma}

\begin{proof}
Let $v$ be a leaf of $G$ with neighbor $u$, let $H=G-v$, and put $d=X_u$ and $X=X_v$. Let $\Phi'_H$ be the torus of corner coordinates $\theta_F$ for the faces $F$ of $H$ other than $\emptyset$ and $\{u\}$, and for $\theta\in\Phi'_H$ put $\varphi(x)=\prod_F\theta_F(x_F)$, where $x$ runs over the states of $H$. (If $G$ is a single edge, $H$ is the vertex $u$, $\Phi'_H$ is a point, and $\varphi=1$.) The faces of $G$ are those of $H$ together with $\{v\}$ and $\{u,v\}$, so in corner coordinates for $G$,
\[
p(x,k)=\varphi(x)\,c_{x_u,k},\qquad c_{jk}=\theta_\emptyset\,\theta_u(j)\,\theta_v(k)\,\theta_{uv}(j,k),
\]
and, as in the proof of Theorem~\ref{thm:slice}, $\Phi_G\cong T':=\Phi'_H\times(\Cs)^{dX}$ and $\mathcal M_G\setminus\mathcal H\cong V=\{f=1\}\subseteq T'$, where $f=\sum_{j,k}T_j(\varphi)\,c_{jk}$ and $T_j(\varphi)=\sum_{x:\,x_u=j}\varphi(x)$. Since $f$ is homogeneous of degree one in $c$, $V$ is smooth, and $\mldeg(G)=(-1)^{D-1}\chi(V)$ with $D=\dim\Phi'_H+dX$ by Huh's theorem~\cite[Thm.~1]{Huh}. The fiber of $V\to\Phi'_H$ over $\varphi$ is $\{c\in(\Cs)^{dX}:\sum_{j,k}T_j(\varphi)c_{jk}=1\}$. If some $T_j(\varphi)=0$, scaling the coordinates $c_{jk}$ for that $j$ is a free action of $\Cs$ on the fiber, so its Euler characteristic is $0$. Otherwise $c_{jk}\mapsto T_j(\varphi)c_{jk}$ identifies the fiber with $\{c\in(\Cs)^{dX}:\sum c_{jk}=1\}$, of Euler characteristic $(-1)^{dX-1}$~\cite[Lemma~3.2]{SivarajanMLD}. Hence, with $U=\{\varphi\in\Phi'_H:T_j(\varphi)\ne0\text{ for all }j\}$,
\[
\mldeg(G)=(-1)^{D-1}(-1)^{dX-1}\chi(U)=(-1)^{\dim\Phi'_H}\chi(U),
\]
which does not depend on $X$. If $G$ is a single edge, $U$ is a point and $\mldeg(G)=1$. Otherwise $G$ has at least two edges, so $u$ has another neighbor, and $H$ is a tree with at least one edge. Taking $X=1$, the factor $\theta_{uv}(x_u,0)$ can be absorbed into an edge of $H$ at $u$, so $\mathcal M_G\cong\mathcal M_H$ and $\mldeg(G)=\mldeg(H)$. The claim follows by induction on the number of edges.
\end{proof}

\section{Beta invariants of marginals of bounded rank}\label{sec:beta}

For a $2\times m$ matrix with nonzero columns we call its columns, as points of $\PP^1$, its points.

\begin{lemma}\label{lem:rank2}
Let $P\in\C^{2\times d_1}$ have rank $2$ and nonzero columns $p_i$, let $Q\in\C^{2\times d_2}$ have nonzero columns $q_j$, and put $A=P^{\top}Q$. Let $S$ be the number of distinct points among the $p_i$, $T$ the number of distinct points among the $q_j^{\perp}$, and $\Pi$ the number of points common to the two sets. Then
\[
\beta(M_A)=(S-1)(T-1)+1-\Pi.
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:UA} it suffices to compute $\chi(U_A)$. Let $L=\ker P$. A point $y\in U_A$ is not in $L$, and $[Py]\in\PP^1$ avoids the $T$ points $q_j^{\perp}$. The fiber of $y\mapsto[Py]$ over $[z]$ is $(H_z\setminus L)\cap(\Cs)^{d_1}/\Cs$, where $H_z=\{\sum_iy_i\det(p_i,z)=0\}\supseteq L$. If $[z]$ is not a point of $P$, all coefficients of $H_z$ are nonzero, and $H_z\cap(\Cs)^{d_1}/\Cs$ has Euler characteristic $(-1)^{d_1}$~\cite[Lemma~3.2]{SivarajanMLD}. If $[z]$ is a point of $P$, scaling the coordinates $y_i$ with $p_i\sim z$ is a free $\Cs$-action, so the Euler characteristic is $0$. Finally, $L\cap(\Cs)^{d_1}/\Cs$ is the complement of the coordinate hyperplanes in $\PP(L)$, whose matroid is dual to that of the columns of $P$, so its Euler characteristic is $(-1)^{d_1-3}\beta(M_P^*)=(-1)^{d_1-3}\beta(M_P)=(-1)^{d_1-1}(S-2)$ (since $d_1\ge2$, $\beta$ is invariant under duality); this also holds in the boundary case $d_1=2$. By additivity and Fubini's theorem,
\[
\chi(U_A)=(-1)^{d_1}\bigl[(2-T-(S-\Pi))+(S-2)(2-T)\bigr]=(-1)^{d_1-1}\bigl[(S-1)(T-1)+1-\Pi\bigr].\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:rankr}
For generic $P\in\C^{r\times d_1}$ and $Q\in\C^{r\times d_2}$ with $1\le r\le\min(d_1,d_2)$,
\[
\beta\bigl(M_{P^{\top}Q}\bigr)=\sum_{i=0}^{r-1}\binom{d_1-1}{i}\binom{d_2-1}{i}.
\]
\end{proposition}

For $r=\min(d_1,d_2)$ this is $\binom{d_1+d_2-2}{d_1-1}$, the beta invariant for a generic matrix.

\begin{proof}
The columns $a_j=P^{\top}q_j$ lie in the row space of $P$, a generic $r$-dimensional subspace of $\C^{d_1}$, and for $|T|=t$ the span of $\{a_j\}_{j\in T}$ is a generic subspace of dimension $\min(t,r)$. Thus, for $S\subseteq[d_1]$,
\[
\rk\bigl(\{e_i\}_{i\in S}\cup\{a_j\}_{j\in T}\bigr)=\min\bigl(d_1,|S|+\min(t,r)\bigr).
\]
If $d_1=1$, then $r=1$ and $\beta=1$; assume now $d_1\ge2$. Substituting into the definition of $\beta$ and applying $\sum_{j\le k}(-1)^j\binom nj=(-1)^k\binom{n-1}k$ twice to the sum over $S$ gives
\[
\beta=\sum_{t=1}^{r-1}\binom{d_2}{t}\binom{d_1-2}{t-1}+\binom{d_1-2}{r-1}\binom{d_2-1}{r-1}.
\]
At $r=1$ both sides equal $1$, and passing from $r$ to $r+1$ adds $\binom{d_1-1}{r}\binom{d_2-1}{r}$ to both sides by Pascal's rule.
\end{proof}

\begin{proposition}\label{prop:upper}
If $A\in\C^{d_1\times d_2}$ has rank at most $r$, then $\beta(M_A)\le\beta_r:=\sum_{i<r}\binom{d_1-1}{i}\binom{d_2-1}{i}$.
\end{proposition}

\begin{proof}
If $A$ has a zero column, $\beta(M_A)=0$; assume not. For $s\in\C^{d_1+d_2}$ with $\sum_ks_k=0$, consider the master function $\Psi_{A,s}(y)=\prod_iy_i^{s_i}\prod_j(A^{\top}y)_j^{s_{d_1+j}}$ on $U_A$. By Huh's theorem~\cite[Thm.~1]{Huh} and~\eqref{eq:UA}, for $s$ outside a proper Zariski-closed subset depending on $A$, $\Psi_{A,s}$ has exactly $\beta(M_A)$ critical points on $U_A$, all nondegenerate. The variety $R_r$ of $d_1\times d_2$ matrices of rank at most $r$ is irreducible, so by Proposition~\ref{prop:rankr} the pairs $(A,s)$ for which there are exactly $\beta_r$ critical points, all nondegenerate, contain a nonempty Zariski-open subset $W$ of $R_r\times\{\sum s=0\}$, which is therefore dense in the Euclidean topology. Fix $A_0\in R_r$ and $s_0$ generic for $A_0$, with critical points $y_1,\dots,y_\beta$. The critical equations $d\log\Psi_{A,s}=0$ are holomorphic in $(A,s,y)$ on the smooth ambient space $\C^{d_1\times d_2}\times\{\sum s=0\}\times\PP^{d_1-1}$ where $y_i\ne0$ and $(A^{\top}y)_j\ne0$, so by the implicit function theorem each $y_k$ extends to a holomorphic family of critical points for $(A,s)$ near $(A_0,s_0)$; these remain pairwise distinct and in $U_A$. Restricting to $R_r\times\{\sum s=0\}$, every Euclidean neighborhood of $(A_0,s_0)$ meets $W$, giving $\beta_r\ge\beta(M_{A_0})$.
\end{proof}

\begin{corollary}\label{cor:bases}
Let $G$ be a cycle and $v$ a vertex of $G$ with neighbors $u,w$, and let $r$ be the least size of a vertex of the path $G-v$. Then $W(s)=0$ in~\eqref{eq:weights} for $s>\beta_r$. If $G$ has a binary vertex other than $v$, then $\beta_r\le(d_1-1)(d_2-1)+1$, with equality when $r=2$.
\end{corollary}

\begin{proof}
The marginal of the path factors as a product of edge matrices and diagonal matrices, through every vertex of the path, so its rank is at most $r$. Apply Proposition~\ref{prop:upper}.
\end{proof}

\begin{proposition}\label{prop:top}
Let $G$ be a cycle with a binary vertex $b\ne v$, and let $B=(d_1-1)(d_2-1)+1$. Let $\mathcal G\subseteq\Phi'_N$ be the set where every entry and every $2\times2$ minor of $A(\varphi)$ is nonzero. Then $\mathcal G$ is a smooth very affine variety, and the coefficient of $B^X$ in $\mldeg(G)$ is the number of critical points of a generic master function on $\mathcal G$. In particular it is nonnegative.
\end{proposition}

\begin{proof}
The marginal factors through $b$ as $A=P^{\top}Q$ with $P\in\C^{2\times d_1}$ and $Q\in\C^{2\times d_2}$. A $2\times2$ minor in rows $i,i'$ and columns $j,j'$ is $\det(p_i,p_{i'})\det(q_j,q_{j'})$, and $A_{ij}=0$ exactly when $p_i$ is the point $q_j^{\perp}$. By Lemma~\ref{lem:rank2}, $\beta(M_A)=B$ if and only if $S=d_1$, $T=d_2$, and $\Pi=0$, that is, on $\mathcal G$. (If some $p_i=0$, then $e_i$ is a coloop of $M_A$ and $\beta(M_A)=0$ for $d_1\ge2$; if $P$ or $Q$ has rank at most one, then $\beta(M_A)\le1<B$ unless $B=1$, in which case the statement is trivial.) Thus the coefficient is $(-1)^{\dim\Phi'_N}\chi(\mathcal G)$. Since $\mathcal G$ is the complement of a hypersurface in a torus, it is smooth and very affine, and by Huh's theorem this is the number of critical points of a generic master function.
\end{proof}

\section{Pushforward through a \texorpdfstring{$2\times J$}{2xJ} matrix}\label{sec:push}

We identify a nonzero vector $(a,b)\in\C^2$ with the point $a/b\in\PP^1$, so that $0$ and $\infty$ correspond to a vanishing top and bottom entry, respectively, and write $Z$ for the zero vector. Let $T_J=(\Cs)^J/\Cs$ be the torus of $\PP^{J-1}$, and put $U=\one_{\Cs}$ on $\PP^1$.

\begin{lemma}\label{lem:P}
Let $J\ge2$, let $a_1,\dots,a_J\in\C^2$, and let $\pi\colon T_J\to\PP^1\sqcup\{Z\}$ be the map $y\mapsto\bigl[\sum_ky_ka_k\bigr]$, a constructible map whose restrictions to the closed set $\pi^{-1}(Z)$ and to its complement are morphisms.
\begin{enumerate}
\item If some $a_k=0$, then $\pi_*\one_{T_J}=0$.
\item Otherwise let $P\subseteq\PP^1$ be the set of distinct points among the $a_k$, and set $m=|P|$. Then
\[
\pi_*\one_{T_J}=(-1)^J\Bigl[(m-1)\one_{\PP^1}-\sum_{p\in P}\delta_p+(2-m)\,\delta_Z\Bigr].
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Scaling $y_k$ is a free $\Cs$-action preserving the fibers of $\pi$.

(2) Suppose first $m\ge2$. For $z\in\PP^1$ let $H_z=\{y:\sum_ky_k\det(a_k,z)=0\}$. Then $\pi^{-1}(z)=(H_z\cap T_J)\setminus\pi^{-1}(Z)$, and $\pi^{-1}(Z)\subseteq H_z$ for every $z$; put $\zeta=\chi(\pi^{-1}(Z))$. If $z\notin P$, all coefficients $\det(a_k,z)$ are nonzero, and rescaling the coordinates identifies $H_z\cap T_J$ with the complement in $\{\sum y_k=0\}\cong\PP^{J-2}$ of $J$ hyperplanes in general position, whose Euler characteristic is $(-1)^J$. If $z=p\in P$, the set $I=\{k:a_k\sim p\}$ is proper and nonempty, and scaling $(y_k)_{k\in I}$ is a free $\Cs$-action on $H_p\cap T_J$, so $\chi(H_p\cap T_J)=0$. Hence the fibers have Euler characteristic $(-1)^J-\zeta$ off $P$, $-\zeta$ on $P$, and $\zeta$ at $Z$. Since $\chi(T_J)=0$,
\[
\bigl((-1)^J-\zeta\bigr)(2-m)-m\zeta+\zeta=0,
\]
so $\zeta=(-1)^J(2-m)$, which gives the formula. If $m=1$, then $\pi(y)=p$ when $\sum_ky_k\ne0$ and $\pi(y)=Z$ otherwise, and the identities $\chi(\{\sum y_k=0\}\cap T_J)=(-1)^J$ and $\chi(T_J)=0$ give the formula.
\end{proof}

The hypothesis $J\ge2$ is needed: for $J=1$ the torus $T_1$ is a point and $\pi_*\one_{T_1}=\delta_{[a_1]}$. If $a_1\ne0$ this agrees with~(2) on $\PP^1$, but the coefficient of $\delta_Z$ is $0$ rather than $-1$.

The type of a $2\times2$ matrix with columns $w_1,w_2\in\Cs$ is determined by its odds ratio $\psi=w_1/w_2$, and the type of a matrix with a zero entry is determined by its zero pattern.

\begin{lemma}\label{lem:R}
Push measures on pairs $(w_1,w_2)\in(\PP^1\sqcup\{Z\})^2$ forward to the type of the matrix with columns $w_1,w_2$. Then $U\otimes U\mapsto0$; $U\otimes\delta_q\mapsto\one_{\Cs}$ in $\psi$ if $q\in\Cs$; $U\otimes\delta_q\mapsto0$ if $q\in\{0,\infty,Z\}$; and $\delta_p\otimes\delta_q\mapsto\delta_{\type(p,q)}$. The same holds with the factors exchanged, and the diagonal $\one_{\{(w,w):w\in\Cs\}}$ maps to $0$.
\end{lemma}

\begin{proof}
The fibers are, respectively: copies of $\Cs$; single points; copies of $\Cs$, since the type of $(w,q)$ does not depend on $w$; points; and a copy of $\Cs$ over $\psi=1$.
\end{proof}

\section{Cycles with a binary vertex}\label{sec:cycles}

We write $C(c_1,\dots,c_n)$ for the cycle whose vertices, in cyclic order, have sizes $c_1,\dots,c_n$.

\subsection{The four-cycle}

\begin{theorem}\label{thm:c4}
For $J,K,L\ge1$,
\begin{multline*}
\mldeg C(2,J,K,L)\\=\sum_{s,t,\pi}(-1)^{J+L+s+t+\pi}\stirling Js\stirling Lt\binom s\pi\binom t\pi\pi!\,(s+t-\pi-1)!\,\bigl((s-1)(t-1)+1-\pi\bigr)^{K},
\end{multline*}
summed over $1\le s\le J$, $1\le t\le L$, and $0\le\pi\le\min(s,t)$.
\end{theorem}

\begin{proof}
Slice at the vertex of size $K$ (Theorem~\ref{thm:slice}). Then $N$ is the path with sizes $J,2,L$, and $\Phi'_N$ has dimension $J+L-1$: in corner coordinates the edge matrices $E_u$ and $E_w$ have columns $(1,\alpha_j)$ and $(1,\gamma_l)$ with $\alpha_0=\gamma_0=1$, and the middle factor is $\operatorname{diag}(1,\theta)$. Sending $(\alpha,\gamma,\theta)$ to $\bigl((1,\alpha_1,\dots,\alpha_{J-1}),\,(-1/\theta,-1/(\theta\gamma_1),\dots,-1/(\theta\gamma_{L-1}))\bigr)$ modulo common scaling gives an isomorphism $\Phi'_N\cong\bigl((\Cs)^J\times(\Cs)^L\bigr)/\Cs$. Under this isomorphism, the marginal $A=E_u^{\top}\operatorname{diag}(1,\theta)E_w$ has the form in Lemma~\ref{lem:rank2}, with $S=s$ the number of distinct points $\alpha_j$, $T=t$ the number of distinct annihilator points $-1/(\theta\gamma_l)$, and $\Pi=\pi$ the number of coincidences between the two sets (corresponding to vanishing entries $1+\theta\alpha_j\gamma_l=0$). A stratum with given set partitions of $[J]$ and $[L]$ into $s$ and $t$ blocks and a given matching of $\pi$ blocks is isomorphic to $\Conf_n(\Cs)/\Cs$ with $n=s+t-\pi$, whose Euler characteristic is $(-1)^{n-1}(n-1)!$ by~\eqref{eq:conf}. There are $\stirling Js\stirling Lt\binom s\pi\binom t\pi\pi!$ such strata, and the sign is $(-1)^{J+L-1}(-1)^{n-1}=(-1)^{J+L+s+t+\pi}$.
\end{proof}

For $J=L=2$ the sum gives $\mldeg C(2,2,K,2)=6\cdot2^K-11$, which is $13$ for $K=2$~\cite{GMS}. Table~\ref{tab:c4} lists further values. Exchanging the two binary vertices of $C(2,2,K,L)$ gives $\mldeg C(2,2,K,L)=\mldeg C(2,2,L,K)$, which is not visible in the formula; for example, both $C(2,2,3,4)$ and $C(2,2,4,3)$ have maximum likelihood degree $1117$.

\begin{table}[htbp]
\centering\small
\caption{$\mldeg C(2,J,K,L)$ from Theorem~\ref{thm:c4}.}\label{tab:c4}
\begin{tabular}{lrrrrr}
\toprule
$(J,L)$ & $K=1$ & $K=2$ & $K=3$ & $K=4$ & $K=5$\\
\midrule
$(2,2)$ & 1 & 13 & 37 & 85 & 181\\
$(2,3)$ & 1 & 37 & 253 & 1117 & 4141\\
$(3,3)$ & 1 & 109 & 2125 & 20773 & 153181\\
$(2,4)$ & 1 & 85 & 1117 & 8653 & 51661\\
$(3,4)$ & 1 & 253 & 9973 & 179749 & 2255941\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}\label{cor:c4exp}
For fixed $K$ there are rational numbers $c_{ab}=c_{ba}$ such that for all $J,L\ge1$,
\[
\mldeg C(2,J,K,L)=\sum_{a,b=1}^{K}c_{ab}\,a^Jb^L.
\]
For example,
\begin{align*}
K=2:\quad&3\cdot2^J2^L-6(2^J+2^L)+13,\\
K=3:\quad&26\cdot3^J3^L-66(2^J3^L+3^J2^L)+54(3^J+3^L)\\&\qquad+171\cdot2^J2^L-144(2^J+2^L)+127.
\end{align*}
(These coefficients are in fact integers for all $K\le7$, though our proof shows only rationality.)
\end{corollary}

\begin{proof}
Slicing at the vertex of size $J$, whose neighbors have sizes $2$ and $K$, Corollary~\ref{cor:bases} shows that for fixed $L$ the function $J\mapsto\mldeg C(2,J,K,L)$ is a combination of $1^J,\dots,K^J$, and likewise in $L$ for fixed $J$. Solving for the coefficients of $a^J$ from the values at $J=1,\dots,K$ shows that they are combinations of $1^L,\dots,K^L$. The coefficients $c_{ab}$ are therefore determined by the values for $1\le J,L\le K$, which Theorem~\ref{thm:c4} provides, and $c_{ab}=c_{ba}$ because $C(2,J,K,L)\cong C(2,L,K,J)$.
\end{proof}

\subsection{Cycles with one binary vertex}

Let $C=C(2,L_1,\dots,L_r,K)$ with $r\ge1$, so that the vertex $v$ of size $K$ is adjacent to the binary vertex $b$ and to the vertex of size $L_r$. Every cycle with a binary vertex has this form.

A \emph{state} is a pair $(s,R)$ with $s\ge0$ and $R\subseteq\{0,\infty\}$; it stands for a configuration of points of $\PP^1$ consisting of $s$ distinct points of $\Cs$ and the points of $R$. Put $m=s+|R|$. For $J,L\ge1$ define
\begin{multline*}
T^{J,L}_{(s,R),(s',R')}=(-1)^{JL}\sum_{k+g=s'}\binom sk\Bigl[\prod_{i=0}^{s-k-1}\bigl(-(s'+i)\bigr)\Bigr]\\
\cdot\frac{L!}{g!}\,[x^L]\,(e^{(m-2)x}-1)^{k+|R\cap R'|}(e^{(m-1)x}-1)^{g+|R'\setminus R|},
\end{multline*}
with the standard conventions that an empty product is $1$ and $0^0=1$. Since the series starts in degree $s'+|R'|$, we have $T^{J,L}_{(s,R),(s',R')}=0$ whenever $s'+|R'|>L$ (and $(0,\emptyset)$ is never reached for $L\ge1$), so the matrix product defining
\[
c_t=\sum_{R}\bigl(e_{(0,\{0,\infty\})}\,T^{2,L_1}T^{L_1,L_2}\cdots T^{L_{r-1},L_r}\bigr)_{(t,R)}
\]
is finite.

\begin{theorem}\label{thm:onebinary}
There is a sign $\varepsilon=\pm1$, independent of $K$, such that
\[
\mldeg C(2,L_1,\dots,L_r,K)=\varepsilon\sum_{t\ge1}c_t\,(-1)^{t-1}(t-1)!\,t^{K}.
\]
It is the sign for which the right side equals $1$ at $K=1$.
\end{theorem}

\begin{table}[!t]
\centering\small
\caption{$\mldeg C(2,L_1,L_2,L_3,K)$ from Theorem~\ref{thm:onebinary}.}\label{tab:five}
\begin{tabular}{lrr@{\qquad}lrr}
\toprule
$(L_1,L_2,L_3)$ & $K=2$ & $K=3$ & $(L_1,L_2,L_3)$ & $K=2$ & $K=3$\\
\midrule
$(2,2,2)$ & 41 & 121 & $(2,3,3)$ & 937 & 8857\\
$(2,2,3)$ & 121 & 937 & $(3,2,3)$ & 361 & 2809\\
$(2,3,2)$ & 121 & 361 & $(3,3,2)$ & 937 & 2809\\
$(3,2,2)$ & 121 & 361 & $(3,3,3)$ & 8857 & 84025\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{Slice.} Apply Theorem~\ref{thm:slice} at $v$, with $u=b$ and $w=L_r$, to the path $N=b\,L_1\cdots L_r$. The marginal $A$ is $2\times L_r$, and its columns are the layer-$r$ points. If one of them is $Z$, then $[\Id\mid A]$ has a loop and $\beta=0$. Otherwise $M_A$ is the rank-two matroid of the points $0,\infty$ (the columns of $\Id_2$) and the layer-$r$ points, and $\beta(M_A)$ is the number of its parallel classes minus $2$, that is, the number $t$ of distinct layer-$r$ points in $\Cs$.

\emph{Layers.} For $1\le i\le r$ let $a^{(i)}_1,\dots,a^{(i)}_{L_i}$ be the columns of the marginal on $(b,L_i)$, and let $a^{(0)}$ be the columns of $\Id_2$. In corner coordinates,
\[
a^{(i)}_\ell=\sum_ky^{(i)}_\ell(k)\,a^{(i-1)}_k,\qquad y^{(i)}_\ell(k)=\theta_{L_{i-1}}(k)\,\theta_{L_{i-1}L_i}(k,\ell),
\]
with $\theta_{L_0}=1$. The map from $(\theta_{L_{i-1}},\theta_{L_{i-1}L_i})$ to $(y^{(i)}_\ell)_\ell$, each taken in $T_{L_{i-1}}$, is an isomorphism onto $T_{L_{i-1}}^{L_i}$, except for $i=1$, where the corner normalization fixes the first point of layer $1$. That normalization is the quotient by the scaling of $b$, which multiplies every point of every layer by a common factor, and Lemma~\ref{lem:P} is equivariant for it. Let $\widetilde\Phi$ be the space in which all points of layer $1$ are free; it is $\Phi'_N\times\Cs$, with $\Cs$ acting freely. On $\widetilde\Phi$, the points of layer $i$ are $L_i$ independent pushforwards, as in Lemma~\ref{lem:P}, of uniform points of $T_{L_{i-1}}$ through the matrix of layer $i-1$.

\emph{One layer.} Given a parent layer of size $J$ with $m$ distinct points, none equal to $Z$, each child has law $(-1)^J[(m-1)\one_{\PP^1}-\sum_p\delta_p+(2-m)\delta_Z]$ by Lemma~\ref{lem:P}; for $J=1$ this holds on $\PP^1$ by the remark after Lemma~\ref{lem:P}, and only the coefficient of $\delta_Z$ differs. A child at $Z$ makes all later pushforwards vanish, by Lemma~\ref{lem:P}(1), and gives $\beta=0$ at the last layer, so these may be dropped. The $L$ children are labeled, so their joint configuration is a set partition into blocks with distinct locations. A block at a parent point (the root points in $R\cap R'$, or one of $k$ hit points of $\Cs$) has weight $m-2$ per child, and a block at a new location (a root point in $R'\setminus R$, or one of $g$ new points of $\Cs$) has weight $m-1$ per child. By the exponential formula this gives the factor $\frac{L!}{g!}[x^L](e^{(m-2)x}-1)^{k+|R\cap R'|}(e^{(m-1)x}-1)^{g+|R'\setminus R|}$, where $1/g!$ accounts for the $g$ new blocks being unordered, and the sign is $(-1)^{JL}$.

\emph{Integrating out the parents.} We show by induction on $i$ that, for each root incidence $R$, the measure on the positions of the $s$ distinct points of $\Cs$ of layer $i$ is a constant multiple of $\one_{\Conf_s(\Cs)}$. For $i=1$ this follows from Lemma~\ref{lem:P} on $\widetilde\Phi$. For the inductive step, fix the $s'$ distinct child points; the $s-k$ parents that are not hit range over $\Cs$ minus these points and minus each other, which by~\eqref{eq:conf} contributes $\prod_{i<s-k}(-(s'+i))$, independent of the positions. The factor $\binom sk$ chooses the hit parents. So the child measure is again uniform, with coefficient equal to the transfer entry.

\emph{Closing.} On $\widetilde\Phi$ the final measure is $\sum_tc_t\one_{\Conf_t(\Cs)}$. Since $\widetilde\Phi\to\Phi'_N$ is a trivial principal $\Cs$-bundle compatible with $\Conf_t(\Cs)\to\Conf_t(\Cs)/\Cs$, the measure on $\Phi'_N$ is $\sum_tc_t\one_{\Conf_t(\Cs)/\Cs}$, and integrating $\beta^K=t^K$ with~\eqref{eq:conf} gives the formula up to the sign $(-1)^{\dim\Phi'_N}$, which does not depend on $K$. For $K=1$ the model is that of the path $N$, so its maximum likelihood degree is $1$ by Lemma~\ref{lem:tree}.
\end{proof}

For $r=1$, the transfer gives $c_t=\stirling{L_1}{t}$, and Theorem~\ref{thm:onebinary} is the formula of Brysiewicz and Maraj for $2\times L_1\times K$ tables~\cite{BM}; for $r=2$ it agrees with Theorem~\ref{thm:c4}. Table~\ref{tab:five} lists some values for five-cycles.

\section{Series-parallel networks}\label{sec:sp}

\subsection{The class of networks}
A network is a graph with two distinct terminals. Let $\mathcal N$ be the smallest class of networks with binary terminals that contains the edge and the branches $u-m-w$ with $X_m\ge2$, and is closed under series connection through a binary middle vertex and under parallel connection whenever the result is a simple graph. Equivalently, $\mathcal N$ consists of the simple two-terminal series-parallel networks with binary terminals in which every non-binary vertex has degree two and binary neighbors. For $N\in\mathcal N$ and $K\ge1$, let $N+v_K$ be the graph obtained by adding a vertex of size $K$ joined to both terminals.

\subsection{Types and laws}
The types of $2\times2$ matrices are the odds ratios $\psi\in\Cs$ of matrices without zero entries and the $15$ zero patterns. Relabeling the states of $u$ or of $w$ is an automorphism of the model of $N$ that preserves the quotient $\Phi_N/\{\lambda(x_u)\mu(x_w)\}\cong\Phi'_N$, so every law is invariant under the Klein four-group generated by exchanging the rows and exchanging the columns. Let $\mathcal L$ be the space of Klein-invariant measures of the form
\[
c_{\tg}\,\one_{\Cs\setminus\{1\}}+c_{\tone}\,\delta_1+\sum_{\text{zero patterns}}c(\text{pattern})\,\delta_{\text{pattern}}.
\]
The Klein orbits of zero patterns are: a single zero ($4$ patterns), a zero row ($2$), a zero column ($2$), two zeros on a diagonal ($2$), three zeros ($4$), and the zero matrix ($1$). We write $c_{\tsingle},c_{\tzrow},c_{\tzcol},c_{\tdiag},c_{\ttriple},c_{\tzero}$ for the total coefficient of each orbit, so that each pattern in an orbit of size $o$ has coefficient $c/o$, and we use the coordinates
\[
(c_{\tg},c_{\tone},c_{\tsingle},c_{\tzrow},c_{\tzcol},c_{\tdiag},c_{\ttriple},c_{\tzero})
\]
on $\mathcal L\cong\C^8$. On $\mathcal L$ we define
\[
x=c_{\tone}-c_{\tg},\qquad g=c_{\tg},\qquad y=x+\tfrac14c_{\tsingle}.
\]
The part of $\mu\in\mathcal L$ without zeros is $g\,\one_{\Cs}+x\,\delta_1$, so $x$ is its total mass, and $y-x$ is the coefficient of each single-zero pattern.

\begin{lemma}\label{lem:close}
If $N\in\mathcal N$ has law $\mu_N\in\mathcal L$, then
\[
\mldeg(N+v_K)=\bigl|4y-3x-(2^K-1)g\bigr|.
\]
\end{lemma}

\begin{proof}
The matroid of $[\Id_2\mid A]$ has rank two, and $\beta$ is the number of its parallel classes minus two, or $0$ if it has a loop. So $\beta(M_A)=2$ if $A$ has no zeros and $\psi\ne1$; $\beta=1$ if $A$ has no zeros and $\psi=1$ or if $A$ has exactly one zero; and $\beta=0$ otherwise. Since $\chi(\Cs\setminus\{1\})=-1$, Theorem~\ref{thm:slice} gives $\pm\mldeg(N+v_K)=-2^Kc_{\tg}+c_{\tone}+c_{\tsingle}=4y-3x-(2^K-1)g$, and the maximum likelihood degree is nonnegative.
\end{proof}

\subsection{Parallel connection}

\begin{lemma}\label{lem:par}
If $\mu_1,\mu_2\in\mathcal L$ are the laws of $N_1,N_2$ and $N_1\parallel N_2$ is simple, then its law lies in $\mathcal L$. Its part without zeros is $(g_1x_2+x_1g_2)\one_{\Cs}+x_1x_2\delta_1$, and the coefficient of a zero pattern $P$ is
\[
\sum_{P_1\cup P_2=P}c_1(P_1)\,c_2(P_2),
\]
where $c_i(P_i)$ is the coefficient of the pattern $P_i$ in $\mu_i$, and $c_i(\emptyset)=x_i$. In particular
\[
(x,g,y)(N_1\parallel N_2)=\bigl(x_1x_2,\ g_1x_2+x_1g_2,\ y_1y_2\bigr).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:glue}(1) the law is the pushforward of $\mu_1\otimes\mu_2$ under the entrywise product. On odds ratios this is multiplicative convolution on $\Cs$, with $\one_{\Cs}*\one_{\Cs}=\chi(\Cs)\one_{\Cs}=0$, $\one_{\Cs}*\delta_1=\one_{\Cs}$, and $\delta_1*\delta_1=\delta_1$. The zero pattern of $A_1\odot A_2$ is the union of the zero patterns, and when it is nonempty, the type depends only on that pattern; a matrix without zeros contributes through the total mass $x_i$ of the part without zeros. A single zero at a fixed position arises from (no zero, that zero), (that zero, no zero), and (that zero, that zero), so $x+(y-x)=y$ is multiplicative. Klein invariance is preserved.
\end{proof}

\subsection{Series connection with an edge}

Let $T_e\colon\mathcal L\to\mathcal L$ be the map taking the law of $N$ to the law of $N\cdot e$, where $e$ is an edge. By Lemma~\ref{lem:glue}(2) the new marginal is $A\operatorname{diag}(1,\theta)E$, where the columns of $\operatorname{diag}(1,\theta)E$ are two independent uniform points of $T_2$. Thus the two new columns are independent pushforwards through $A$ as in Lemma~\ref{lem:P}, with $J=2$, and Lemma~\ref{lem:R} gives the type.

\begin{lemma}\label{lem:Te}
$T_e$ is given by Table~\ref{tab:Te}.
\end{lemma}

\begin{table}[htbp]
\centering\small
\caption{The map $T_e$ on the coordinates of $\mathcal L$; row $\tau$ is $T_e$ applied to the law with $c_\tau=1$ and all other coordinates $0$.}\label{tab:Te}
\begin{tabular}{lrrrrrrrr}
\toprule
 & $\tg$ & $\tone$ & $\tsingle$ & $\tzrow$ & $\tzcol$ & $\tdiag$ & $\ttriple$ & $\tzero$\\
\midrule
$\tg$ & 6 & 2 & 8 & $-2$ & 0 & $-2$ & 0 & 0\\
$\tone$ & 0 & 1 & 0 & 0 & $-2$ & 0 & 0 & 1\\
$\tsingle$ & $-2$ & $-1$ & $-2$ & 1 & 0 & 0 & 0 & 0\\
$\tzrow$ & 0 & 0 & 0 & 1 & 0 & 0 & $-2$ & 1\\
$\tzcol$, $\tdiag$, $\ttriple$, $\tzero$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
For $\tg$, take $A=\bigl(\begin{smallmatrix}1&1\\1&\psi\end{smallmatrix}\bigr)$ with $\psi\in\Cs\setminus\{1\}$, whose points are $a_1=1$ and $a_2=1/\psi$. By Lemma~\ref{lem:P} each new column has law $\one_{\PP^1}-\delta_{a_1}-\delta_{a_2}=U+\delta_0+\delta_\infty-\delta_{a_1}-\delta_{a_2}$. By Lemma~\ref{lem:R}, the square of this law pushes forward to
\[
-4\cdot\one_{\Cs}+\bigl(\delta_{0}\otimes\delta_0+\delta_\infty\otimes\delta_\infty\bigr)+\bigl(\delta_0\otimes\delta_\infty+\delta_\infty\otimes\delta_0\bigr)-2\,(\text{single zeros})+2\delta_1+\delta_{\psi}+\delta_{1/\psi},
\]
where the second and third terms are the two zero rows and the two diagonal patterns. Integrating over $\psi\in\Cs\setminus\{1\}$ multiplies the terms that do not depend on $\psi$ by $-1$ and turns $\delta_\psi+\delta_{1/\psi}$ into $2\cdot\one_{\Cs\setminus\{1\}}$. The result is $4\cdot\one_{\Cs}+2\cdot\one_{\Cs\setminus\{1\}}-2\delta_1-(\text{zero rows})-(\text{diagonals})+2\,(\text{single zeros})$, which is the first row. For $\tone$, $A=\bigl(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\bigr)$ has one point, each column has law $\delta_Z-\delta_1$, and the square gives the zero matrix, $-2$ zero columns, and $\delta_1$. For $\tsingle$, $A=\bigl(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\bigr)$ has points $0$ and $1$, each column has law $U+\delta_\infty-\delta_1$, and the square gives $-2\cdot\one_{\Cs}$, a zero row, $-2$ single zeros, and $\delta_1$. For $\tzrow$, $A=\bigl(\begin{smallmatrix}0&0\\1&1\end{smallmatrix}\bigr)$ has the single point $0$, each column has law $\delta_Z-\delta_0$, and the square gives the zero matrix, $-2$ triple zeros, and a zero row. In each case Klein invariance gives the other members of the orbit. A matrix with a zero column gives $0$ by Lemma~\ref{lem:P}(1), which covers $\tzcol$, $\ttriple$, and $\tzero$, and for $\tdiag$ the points are $0$ and $\infty$, so each column has law $U$ and the pair gives $0$ by Lemma~\ref{lem:R}.
\end{proof}

\subsection{Paths and branches}

\begin{proposition}\label{prop:paths}
The law $p_1$ of an edge is $\one_{\Cs}=\one_{\Cs\setminus\{1\}}+\delta_1$. For $l\ge2$, the law $p_l$ of the path with $l$ edges between binary terminals has coordinates
\[
\begin{aligned}
&c_{\tg}=(2l-1)2^{l-1},\quad c_{\tone}=2^l-1,\quad c_{\tsingle}=(l-1)2^{l+1},\quad c_{\tzrow}=c_{\tzcol}=-2(2^{l-1}-1),\\
&c_{\tdiag}=-(2l-3)2^{l-1},\quad c_{\ttriple}=4(2^{l-2}-1),\quad c_{\tzero}=1.
\end{aligned}
\]
In particular $(x,g,y)(p_l)=\bigl(-(2l-3)2^{l-1}-1,\ (2l-1)2^{l-1},\ -(l-2)2^{l-1}-1\bigr)$ for all $l\ge1$, and $p_{l+3}=4p_l-8p_{l+1}+5p_{l+2}$ for $l\ge2$.
\end{proposition}

\begin{proof}
The path with $l+1$ edges is the series connection of the path with $l$ edges and an edge, so $p_{l+1}=T_ep_l$. Applying Table~\ref{tab:Te} to $p_1$ gives the stated $p_2$, and applying it to the stated $p_l$ gives the stated $p_{l+1}$, by a routine identity among functions of the form $\alpha+\beta2^l+\gamma l2^l$ in each coordinate. The recurrence holds because every coordinate is of this form for $l\ge2$, and $(z-1)(z-2)^2=z^3-5z^2+8z-4$.
\end{proof}

Let $V=\operatorname{span}(p_1,p_2,p_3,p_4)\subseteq\mathcal L$. These four laws are linearly independent, and by the recurrence $p_l\in V$ for all $l$; for instance $p_5=4p_2-8p_3+5p_4$.

\begin{proposition}\label{prop:branch}
For $X\ge2$, the law $b_X$ of the branch $u-m-w$ with $X_m=X$ is $b_X=(-1)^X\mathbf v+(-2)^X\mathbf w$, where
\[
\mathbf v=(-6,-5,-8,6,6,6,-16,5),\qquad\mathbf w=(3,2,4,-2,-2,-2,4,-1)
\]
in the coordinates of $\mathcal L$. In particular $b_X\in V$, since $\mathbf v=-4p_1+15p_2-13p_3+3p_4$ and $\mathbf w=p_1-\frac72p_2+\frac{13}4p_3-\frac34p_4$, and
\[
(x,g,y)(b_X)=(-1)^X\bigl(-(2^X-1),\ 3\cdot2^X-6,\ -1\bigr).
\]
\end{proposition}

\begin{proof}
In corner coordinates the $(u,m)$ edge matrix has columns $(1,\alpha_k)$, $k=0,\dots,X-1$, with $\alpha_0=1$, and the two columns of the marginal are $\sum_ky_j(k)(1,\alpha_k)$, $j=0,1$, where $y_0=\theta_m$ and $y_1=\theta_m\theta_{mw}(\cdot,1)$ are independent uniform points of $T_X$. Thus $\Phi'$ is the product of $T_X\times T_X$ with the space of $X$ points $1/\alpha_k\in\Cs$ modulo common scaling. Stratify the first factor by the set partition of $[X]$ given by coincidences; a stratum with $m$ distinct points is $\Conf_m(\Cs)/\Cs$, with Euler characteristic $\gamma_m=(-1)^{m-1}(m-1)!$, and there are $\stirling Xm$ of them. Over a point of a stratum each column has law $(-1)^X[(m-1)(U+\delta_0+\delta_\infty)-\sum_p\delta_p+(2-m)\delta_Z]$ by Lemma~\ref{lem:P}. Push the product forward with Lemma~\ref{lem:R} and integrate over the stratum. The terms $\delta_{p_i}\otimes\delta_{p_j}$ with $i\ne j$ give the odds ratio $p_i/p_j$; the fiber of the ratio map $\Conf_m(\Cs)/\Cs\to\Cs\setminus\{1\}$ is $\Conf_{m-2}(\Cs\setminus\{1,\psi\})$, so each of the $m(m-1)$ ordered pairs contributes $(-1)^m(m-1)!\,\one_{\Cs\setminus\{1\}}=-\gamma_m\one_{\Cs\setminus\{1\}}$. All other terms are constant on the stratum. Collecting, the stratum contributes $\gamma_m$ times
\[
\begin{aligned}
&c_{\tg}=-3m(m-1),\quad c_{\tone}=-2m(m-1)+m,\quad c_{\tsingle}=-4m(m-1),\\
&c_{\tzrow}=c_{\tdiag}=2(m-1)^2,\quad c_{\tzcol}=-2m(2-m),\\
&c_{\ttriple}=4(m-1)(2-m),\quad c_{\tzero}=(2-m)^2.
\end{aligned}
\]
Put $\omega_m=(-1)^mm!=-m\gamma_m$. Summing over $m$ with the weights $\stirling Xm$, we use $\sum_m\stirling Xm\gamma_m=0$ for $X\ge2$ (the coefficient of $z^X/X!$ in $\log(1+(e^z-1))=z$), and $\sum_m\stirling Xm(\zeta)_m=\zeta^X$ for the falling factorial $(\zeta)_m$ at $\zeta=-1$ and $\zeta=-2$, giving $\sum_m\stirling Xm\omega_m=(-1)^X$ and $\sum_m\stirling Xm\omega_m\,m=(-2)^X-(-1)^X$. Since $m\gamma_m=-\omega_m$ and $m^2\gamma_m=-m\,\omega_m$, each coefficient above, multiplied by $\gamma_m$, is a combination of $\gamma_m$, $\omega_m$, and $m\,\omega_m$, and the sums give the stated $\mathbf v$ and $\mathbf w$. For example, $\gamma_m\,c_{\tg}=3(m-1)\omega_m$ sums to $3((-2)^X-2(-1)^X)$. The expressions of $\mathbf v$ and $\mathbf w$ in terms of $p_1,\dots,p_4$ are checked from Proposition~\ref{prop:paths}.
\end{proof}

\subsection{The calculus}

\begin{table}[htbp]
\centering\small
\caption{Parallel connections of paths, in the basis $p_1,p_2,p_3,p_4$ of $V$, computed with Lemma~\ref{lem:par}. Moreover $p_1\parallel p_l=x(p_l)\,p_1$ for $l\ge2$.}\label{tab:par}
\begin{tabular}{lrrrr}
\toprule
 & $p_1$ & $p_2$ & $p_3$ & $p_4$\\
\midrule
$p_2\parallel p_2$ & $-18$ & $20$ & $-39/2$ & $9/2$\\
$p_2\parallel p_3$ & $-60$ & $79$ & $-78$ & $18$\\
$p_2\parallel p_4$ & $-168$ & $235$ & $-234$ & $54$\\
$p_3\parallel p_3$ & $-200$ & $340$ & $-328$ & $75$\\
$p_3\parallel p_4$ & $-560$ & $1044$ & $-1001$ & $228$\\
$p_4\parallel p_4$ & $-1568$ & $3236$ & $-3068$ & $695$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:sp}
Let $N\in\mathcal N$. Define $(x,g,y)(N)$ recursively by $(0,1,0)$ for an edge, Proposition~\ref{prop:branch} for a branch, the rule
\[
(x,g,y)(N_1\parallel N_2)=(x_1x_2,\ g_1x_2+x_1g_2,\ y_1y_2)
\]
for parallel connection, and, in the coordinates $s=3x+g-4y$, $t=4x+2g-4y$, $u=x+g-y$, the rule
\[
(s,t,u)(N_1\cdot N_2)=(s_1s_2,\ t_1t_2,\ u_1t_2+t_1u_2)
\]
for series connection. Then for every $K\ge1$,
\[
\mldeg(N+v_K)=\bigl|4y-3x-(2^K-1)g\bigr|=\bigl|s-(2^{K-1}-1)(t-4u)\bigr|.
\]
\end{theorem}

\begin{proof}
We show that $\mu_N\in V$ and that $(x,g,y)(\mu_N)$ satisfies the recursion; Lemma~\ref{lem:close} then gives the formula, and the second expression is the same linear form in $(s,t,u)$.

\emph{Every law lies in $V$.} Edges and branches lie in $V$ by Propositions~\ref{prop:paths} and~\ref{prop:branch}. The series connection of laws is bilinear and associative (Lemma~\ref{lem:glue}), and $p_a\cdot p_b=p_{a+b}\in V$ since concatenating paths gives a path, so $V\cdot V\subseteq V$. By Table~\ref{tab:par} and bilinearity, $V\parallel V\subseteq V$; the product $p_1\parallel p_1$ does not occur, since parallel connection must produce a simple graph, and $p_1\parallel p_l=x(p_l)p_1$ for $l\ge2$ by Lemma~\ref{lem:par}, since the edge law has no zero patterns and its part without zeros is $\one_{\Cs}$.

\emph{The rules.} The parallel rule holds on all of $\mathcal L$ by Lemma~\ref{lem:par}. For the series rule, both sides are bilinear on $V\times V$, so it suffices to check it on $p_a\cdot p_b=p_{a+b}$. By Proposition~\ref{prop:paths}, $(s,t,u)(p_l)=(1,\ 2^l,\ l2^{l-1})$ for all $l\ge1$, and $(1,2^{a+b},(a+b)2^{a+b-1})=(1\cdot1,\ 2^a2^b,\ a2^{a-1}2^b+2^ab2^{b-1})$.
\end{proof}

\begin{remark}
Under series connection the coordinates $(s,t,u)$ multiply as in $\C\times\C[\epsilon]/(\epsilon^2)$, with $t+\epsilon u$ in the second factor, and under parallel connection the coordinates $(x,g,y)$ multiply in the same algebra, with $x+\epsilon g$ in the second factor. The coordinate $s$ equals $-\int\beta\,d\mu_N$, so $|s(N)|=\mldeg(N)$ by Theorem~\ref{thm:slice} with $K=1$, and multiplicativity of $s$ under series connection reflects that the model of a graph with a cut vertex is a product.
\end{remark}

\begin{corollary}\label{cor:sp}
\begin{enumerate}
\item For $n\ge3$, the cycle of length $n$ with one vertex of size $K$ and all other vertices binary has
\[
\mldeg C(2,\dots,2,K)=(2n-5)\,2^{n-3}(2^K-2)+1;
\]
in particular the binary $n$-cycle has maximum likelihood degree $(2n-5)2^{n-2}+1$.
\item The binary theta graph $\theta(l_1,\dots,l_N)$, consisting of $N\ge2$ paths with $l_i$ edges between two vertices, at most one of them with $l_i=1$, has
\[
\mldeg\theta(l_1,\dots,l_N)=4\prod_ia_i-3\prod_ic_i+\sum_ig_i\prod_{j\ne i}c_j,
\]
where $a_l=(l-2)2^{l-1}+1$, $c_l=(2l-3)2^{l-1}+1$, and $g_l=(2l-1)2^{l-1}$.
\item Let the graph $K_{2,N}$ ($N\ge1$) have binary hubs, and let its other vertices have sizes $X_1,\dots,X_N\ge1$. Then
\[
\mldeg K_{2,N}=3(N-1)\prod_iQ_i-3e_{N-1}(Q)+4,\qquad Q_i=2^{X_i}-1
\]
(with the convention $e_0(Q)=1$ when $N=1$).
\end{enumerate}
\end{corollary}

\begin{proof}
(1) The cycle is $p_{n-2}+v_K$, and with $(x,g,y)(p_{n-2})$ from Proposition~\ref{prop:paths}, $4y-3x-(2^K-1)g=-\bigl((2n-5)2^{n-3}(2^K-2)+1\bigr)$.
(2) The theta graph is $(p_{l_1}\parallel\dots\parallel p_{l_N})+v_1$, since adding a vertex of size one does not change the model. With $(x,g,y)(p_l)=(-c_l,g_l,-a_l)$ the parallel rule gives $x=(-1)^N\prod c_i$, $y=(-1)^N\prod a_i$, and $g=(-1)^{N-1}\sum_ig_i\prod_{j\ne i}c_j$, so $4y-3x-g=(-1)^N\bigl(4\prod_ia_i-3\prod_ic_i+\sum_ig_i\prod_{j\ne i}c_j\bigr)$. The expression in parentheses is positive: if some $l_k=1$ (then $a_k=c_k=0$, $g_k=1$) it equals $\prod_{j\ne k}c_j>0$; otherwise $c_i>0$, and putting $s_i=(2^{l_i-1}-1)/c_i\in(0,1)$ gives $a_i/c_i=(1-s_i)/2$ and $g_i/c_i=1+2s_i+1/c_i>1+2s_i$, so dividing by $\prod_ic_i$ gives a quantity strictly greater than $4\prod_i\frac{1-s_i}{2}-3+\sum_i(1+2s_i)$, which is $s_1+s_2+s_1s_2>0$ for $N=2$ and positive for $N\ge3$ (since $(N-3)+2\sum_is_i>0$).
(3) The graph $K_{2,N}$ is $(b_{X_1}\parallel\dots\parallel b_{X_N})+v_1$. For $X=1$ the branch has the law $\delta_1$ of the all-ones marginal, with $(x,g,y)=(1,0,1)$, the unit of the parallel rule; so for all $X\ge1$, $(x,g,y)(b_X)=(-1)^X(-Q,3(Q-1),-1)$ with $Q=2^X-1$. With $\eta=\prod_i(-1)^{X_i+1}$, the parallel rule gives $x=\eta\prod_iQ_i$, $y=\eta$, and $g=-3\eta\sum_i(Q_i-1)\prod_{j\ne i}Q_j$, so $4y-3x-g=\eta\bigl(4-3\prod_iQ_i+3N\prod_iQ_i-3e_{N-1}(Q)\bigr)$. Rewritten as $3\bigl(\sum_i(1-1/Q_i)-1\bigr)\prod_iQ_i+4$, this equals $1$ if at most one $Q_i>1$, and the parenthesized factor is positive if at least two $Q_i\ge3$ (since then $1-1/Q_i\ge2/3$ for each of them), so the absolute value may be dropped.
\end{proof}

For example, the binary $K_{2,N}$ has maximum likelihood degree $(2N-3)3^N+4$, which is $13$, $85$, $409$, and $1705$ for $N=2,\dots,5$, and the binary theta graph $\theta(2,2,2)=K_{2,3}$ has $85$.

\section{Further questions}\label{sec:open}

On a cycle with a binary vertex, Corollary~\ref{cor:bases} bounds the bases of $\mldeg$ as a function of $X$ by $B=(d_1-1)(d_2-1)+1$, and Proposition~\ref{prop:top} shows that the coefficient of $B^X$ is nonnegative. In all cases we computed, every base $1,\dots,B$ occurs.

\begin{conjecture}\label{conj:bases}
On a cycle whose vertices all have size at least two, one of them binary, the coefficient of $s^X$ in $\mldeg$ is nonzero for every $1\le s\le B$, and the coefficient of $B^X$ is positive.
\end{conjecture}

For the no-three-way interaction models, the analogous coefficient of the largest base is the maximum likelihood degree of the moduli space $X(I,I+J)$, and its positivity is open as well~\cite{SivarajanMLD}.

Theorem~\ref{thm:slice} applies to cycles with no binary vertex, but then the marginals have rank at least three, and the weights in~\eqref{eq:weights} require Euler characteristics of strata of products of edge matrices of higher rank. Graphs with separators of size three, such as $K_4$ or $K_{3,3}$, have no vertex of degree two at all, and slicing at a vertex of degree three requires, in place of $\beta(M_A)$, the maximum likelihood degree of a three-way independence model scaled by the marginal tensor. Theta graphs with a hub that is not binary are not covered either. If the other hub is binary, the marginal of each path still has rank at most two, but the non-binary hub has degree at least three, so the calculus of Section~\ref{sec:sp} does not apply; if neither hub is binary, the marginal has rank greater than two, and the parallel connection of laws is no longer governed by the odds ratio of a $2\times2$ matrix.

\section*{Acknowledgments}
The author expresses gratitude for the contributions of Claude Opus 5.5.

\end{document}